\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cP}{\mathcal P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\T}{^{\top}}

\title[Averages of clipped gradients]{Averages of clipped gradients\\ can follow any smooth vector field}
\author{Chris Ozols}
\date{December 29, 2026}
\subjclass[2020]{90C25 (primary), 37C10, 68T05 (secondary)}
\keywords{gradient clipping, normalized gradients, gradient flow, universality, limit cycle, Jacobi polynomials}

\begin{document}

\begin{abstract}
Let $f_1,\dots,f_N$ be smooth functions on $\R^{d+k}$ whose average is $\frac12|z|^2$ and whose Hessians differ from the identity by at most $\rho<1$ in operator norm. We study the flow obtained by shortening each gradient $\nabla f_i$ to length at most $1$ before averaging, as in differentially private training. Without the clipping every solution goes straight to $0$. If $k\ge1$ and $\rho^2>4(d-1)(1-\rho)$, then the clipped flow can follow every smooth vector field on the unit ball of $\R^d\times\{0\}$ up to a constant change of speed, with uniform contraction to first order in the directions normal to $\R^d\times\{0\}$. This holds exactly for smooth $f_i$, and with arbitrarily small $C^1$ error for quadratic $f_i$. If the condition fails, then some fields cannot be approximated. In terms of the bound $(1+\rho)/(1-\rho)$ for the condition numbers of the Hessians, the threshold is $4d-3+4\sqrt{d(d-1)}$. We also show that periodic orbits exist for some $f_i$ on $\R^n$ if and only if $n\ge3$ and $\rho>2\sqrt2-2$, and that six quadratic functions are then enough for an attracting one. So the clipped flow has no nonconstant periodic orbit, in any dimension, if the condition numbers are bounded by a number less than $5+4\sqrt2\approx10.66$. The first theorem and the statement that there are no periodic orbits below the threshold have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

For $g\in\R^n$ let
\[
C(g)=\frac{g}{\max(1,|g|)}
\]
be the vector $g$ clipped to length at most $1$. In differentially private training one clips the gradient of the loss of each training example, averages, adds noise, and moves against the result~\cite{ACG16}. Clipping is a nonlinear operation, so the average of the clipped gradients can differ a lot from the gradient of the average. It is well known that this can move or create stationary points~\cite{CWH20,KHS23}, and that a clipped gradient need not be the gradient of any function~\cite{SSTT21}. Boudou et al.~\cite{BLGB26} show that in more than one dimension only positively affine aggregation rules preserve the monotonicity of the gradients of convex functions, so clipping does not. We ask how far this can go if everything else is as simple as possible. Which motions can the average of clipped gradients produce when the average loss is $\frac12|z|^2$ and every single loss is smooth and strongly convex, with a Hessian close to the identity?

Let $d\ge1$, $k\ge0$ and $0\le\rho<1$. We write points of $\R^{d+k}$ as $z=(x,y)$ with $x\in\R^d$ and $y\in\R^k$. Let $f_1,\dots,f_N$ be smooth functions on $\R^{d+k}$, where $N\ge1$, such that
\begin{equation}\label{eq:adm}
\frac1N\sum_{i=1}^Nf_i(z)=\frac12|z|^2\qquad\text{and}\qquad \|\nabla^2f_i(z)-I\|\le\rho\quad\text{for all }z\text{ and }i,
\end{equation}
where $\|\cdot\|$ is the operator norm. The clipped descent field is
\begin{equation}\label{eq:F}
F(z)=-\frac1N\sum_{i=1}^NC(\nabla f_i(z)).
\end{equation}
Without the clipping, this would be the field $-z$. Let $B$ be the closed unit ball in $\R^d$. The following condition decides what $F$ can do on $B\times\{0\}$:
\begin{equation}\label{eq:cond}
k\ge1\qquad\text{and}\qquad\rho^2>4(d-1)(1-\rho).
\end{equation}

\begin{theorem}\label{thm:main}
{\rm(a)} Suppose that~\eqref{eq:cond} holds. Let $V\colon\R^d\to\R^d$ be smooth and let $M>0$. Then there are $8d$ smooth functions $f_i$ with~\eqref{eq:adm} and a constant $c>M$ such that
\begin{enumerate}
\item[(i)] $cF(x,0)=(V(x),0)$ for all $x\in B$, and $F(x,0)\in\R^d\times\{0\}$ for all $x\in\R^d$;
\item[(ii)] $|\nabla f_i(x,0)|>1$ for all $x\in B$ and all $i$;
\item[(iii)] $\ip w{c\,DF(x,0)w}\le-M|w|^2$ for all $x\in B$ and all $w\in\{0\}\times\R^k$.
\end{enumerate}

{\rm(b)} Suppose that~\eqref{eq:cond} holds, and let $V$ and $M$ be as in {\rm(a)} and $\eps>0$. Then there are finitely many quadratic polynomials $f_i$ with~\eqref{eq:adm}, a constant $c>M$ and a function $W\colon\R^d\to\R^d$ such that {\rm(ii)} and {\rm(iii)} hold, $cF(x,0)=(W(x),0)$ for all $x\in\R^d$, and
\[
|W(x)-V(x)|+\|DW(x)-DV(x)\|<\eps\qquad\text{for all }x\in B .
\]

{\rm(c)} Suppose that~\eqref{eq:cond} does not hold. Then for all $f_1,\dots,f_N$ with~\eqref{eq:adm} there is a point $x\in\R^d$ with $|x|=1$ and
\[
\ip{(x,0)}{F(x,0)}\le0 .
\]
\end{theorem}

So in these constructions the subspace $\R^d\times\{0\}$ is invariant. On its unit ball the motion is the prescribed one in~(a) and close to it in~(b), up to a constant change of speed, and there the subspace attracts nearby points to first order. By~(ii) all gradients on this ball are longer than $1$, so there the theorem is also about averages of the \emph{normalized} gradients $\nabla f_i/|\nabla f_i|$. In the situation of~(c), the field $V(x)=x$ cannot be approximated: if $x$ is as in~(c) and $c>0$, then the first component of $cF(x,0)$ has distance at least $1$ from $x$.

For $d=1$, condition~\eqref{eq:cond} says that $k\ge1$ and $\rho>0$. For $d=2$ it says that $k\ge1$ and $\rho>2\sqrt2-2\approx0.828$. The eigenvalues of the Hessians lie in $[1-\rho,1+\rho]$. In terms of $\kappa=(1+\rho)/(1-\rho)$, the inequality in~\eqref{eq:cond} is $(\kappa-1)^2>8(d-1)(\kappa+1)$, or
\begin{equation}\label{eq:kappa}
\kappa>4d-3+4\sqrt{d(d-1)} .
\end{equation}

The second result says exactly when the clipped flow can be periodic. For $\rho$ above the threshold for $d=2$, Theorem~\ref{thm:main}(b) gives periodic orbits as soon as there is a third dimension. It turns out that this is the only case, although a periodic orbit in $\R^n$ need not lie in a plane, and that few functions are needed.

\begin{theorem}\label{thm:cycle}
Let $n\ge1$ and $0\le\rho<1$. The following are equivalent:
\begin{enumerate}
\item[(i)] there are smooth functions $f_1,\dots,f_N$ on $\R^n$ with~\eqref{eq:adm} such that $\dot z=F(z)$ has a nonconstant periodic orbit;
\item[(ii)] $n\ge3$ and $\rho>2\sqrt2-2$.
\end{enumerate}
In this case there are six quadratic polynomials $f_i$ with~\eqref{eq:adm} such that $\dot z=F(z)$ has a periodic orbit that attracts all nearby solutions exponentially fast.
\end{theorem}

In terms of $\kappa$ the inequality in~(ii) is $\kappa>5+4\sqrt2\approx10.66$.

\begin{remark}\label{rem:discrete}
Let $\gamma$ be the attracting periodic orbit in Theorem~\ref{thm:cycle}. By the construction in Section~\ref{sec:six}, all gradients on it are longer than~$1$. Since it attracts nearby solutions exponentially fast, it has arbitrarily small compact neighborhoods $U$ such that the flow maps $U$ into its interior and the gradients are longer than $1$ on $U$. We can choose $U$ as a sublevel set of a smooth function whose derivative along $F$ is negative on the boundary of $U$. Then for small $\eta>0$ the map $z\mapsto z+\eta F(z)$, a step of gradient descent with clipping, maps $U$ into itself. If $U$ is small enough, it contains no zero of $F$. So the iteration started in $U$ does not converge.

For small $\eta$ the same argument applies to all updates $z\mapsto z+\eta F(z)+O(\eta^2)$ with an error that is uniform for $z\in U$: they map $U$ into itself, and since $|F|$ has a positive lower bound on $U$, their steps do not tend to~$0$. An example is the implicit step $z\mapsto z'$ with $z'=z+\eta F(z')$, since $F$ is Lipschitz continuous.
\end{remark}

\subsection*{Limits of the result}
The $f_i$ are built for the given field $V$ and are not meant to resemble losses that occur in practice. The proof gives no useful bound for $c$ or for the number of quadratic polynomials in Theorem~\ref{thm:main}(b), and the gradients can be very long. We consider the motion without noise and, except in Remark~\ref{rem:discrete}, in continuous time. The realization and approximation guarantees in Theorem~\ref{thm:main} concern only the unit ball. If~\eqref{eq:cond} holds, then all smooth fields are possible there in the sense of~(a) and~(b). If it does not hold, we show only that some are not, and Theorem~\ref{thm:cycle} excludes periodic orbits below the threshold for $d=2$.

\subsection*{Related work}
Averages of normalized gradients also occur in the theory of voting. There a common decision is moved in small steps. In the simplest case every person contributes a vector of fixed length in the direction of steepest increase of his or her utility. Hylland and Zeckhauser~\cite[footnote~56]{HZ80} expected that there are examples in which such a process does not converge. Benjamin, Carroll, Heffetz and Kimball~\cite{BCHK14} asked whether there can be limit cycles. They searched for them in simulations of the iterated mechanism and did not find any, and they proposed to study the corresponding differential equation~\cite[p.~26, footnote~6]{BCHK14}. Garg et al.~\cite{GKGM19} write that convergence is an open question, except for special cases such as quadratic utilities $-(x-x_v)\T\Omega(x-x_v)$ with the same matrix~$\Omega$ for all voters. For a random process in which one voter at a time moves the decision, they prove under regularity assumptions that if it converges, then its limit is almost surely a directional equilibrium~\cite[Theorem~3]{GKGM19}. Theorem~\ref{thm:cycle} shows that the differential equation can have attracting cycles, even if there are only six voters, whose utilities are strictly concave quadratic polynomials with a round average. Their matrices are not all equal, so this does not contradict the special case above. By Remark~\ref{rem:discrete} the iteration with a small fixed step size then need not converge either. This also holds for the iterated mechanism in~\cite[pp.~26--27]{BCHK14}. In each step of it, the voters choose vectors of length at most~$1$ that form a Nash equilibrium for their utilities at the new position. Near our orbit no voter is close to his or her preferred point, so each of them chooses the normalized gradient at the new position. This is the implicit step in Remark~\ref{rem:discrete}. In the other direction, the differential equation with the field~\eqref{eq:F} has no nonconstant periodic orbit if all utilities are strongly concave and their condition numbers are bounded by a number less than $5+4\sqrt2$, see Remark~\ref{rem:kappa}. For strongly concave utilities with two issues it has none either, whatever the condition numbers are, and this is true both for clipped gradients as in~\eqref{eq:F} and for gradients that are normalized away from the preferred points, see Remarks~\ref{rem:kappa} and~\ref{rem:plane}. About a third of the runs reported in~\cite[Table~1]{BCHK14} had two policy dimensions. As we read the description in~\cite[p.~37]{BCHK14}, the roughly $20$ additional runs that were designed to produce cycles were also two-dimensional. On this reading, the differential equation that corresponds to those examples cannot have a nonconstant periodic orbit that avoids the preferred points. This does not exclude that an iteration with a fixed step size moves back and forth near a stationary point. In the clipped model a voter close to his or her preferred point contributes a shorter vector.

The proof that there are no cycles uses that the flow shrinks the area of surfaces. This way to exclude periodic orbits in higher dimensions goes back to Smith~\cite{Smi86} and to Li and Muldowney~\cite{LM93}. Hou~\cite{Hou03} extends such criteria to vector fields that are not of class~$C^1$. The field~\eqref{eq:F} is not of class~$C^1$ either, and we approximate it by smooth fields.

Results of the form ``every vector field occurs'' are known in other settings. Smale~\cite{Sma76} embedded arbitrary smooth dynamics in the interior of a simplex, up to a change of speed, into systems of competing species, and Andrade, Frongillo and Piliouras~\cite{AFP21} obtained approximate embeddings of $C^1$ flows on a simplex into the replicator dynamics of matrix games over prescribed finite time intervals. By the theorem of Sonnenschein, Mantel and Debreu~\cite{Son73,Man74,Deb74}, aggregate excess demand on compact sets of positive prices is essentially arbitrary, apart from homogeneity and Walras' law. Chiappori and Ekeland~\cite{CE97} and Ekeland and Nirenberg~\cite{EN02} study when a $1$-form can be written locally as a sum $\sum a_i\,du_i$ with positive functions $a_i$ and convex functions $u_i$. Where the gradients are nonzero, an average of $N$ normalized gradients has this form with $a_i=1/(N|\nabla u_i|)$. In Theorem~\ref{thm:main} the $a_i$ are tied to the $u_i$ in this way, the average of the $u_i$ is prescribed, and the Hessians are close to the identity. It is the last condition that leads to a threshold.

\subsection*{Notation}
We write $X=\R^d$, $Y=\R^{d+k}$, $Jx=(x,0)$ and $P(x,y)=x$, so that $P=J\T$. Vectors in $X$ and $Y$ are columns, and $e_1,\dots,e_d$ are the first $d$ standard basis vectors of $Y$. Let $S(x,y)=(x,-y)$. Let $\nu(g)=g/|g|$ for $g\ne0$. Then
\begin{equation}\label{eq:Dn}
D\nu(g)=\frac1{|g|}(I-uu\T),\qquad u=\nu(g).
\end{equation}

\section{The obstruction}

\begin{lemma}\label{lem:trace}
Suppose that~\eqref{eq:cond} does not hold. Let $A$ be a symmetric matrix on $Y$ with $\|A-I\|\le\rho$, let $u\in Y$ with $|u|=1$, and let $0\le\theta\le1$. Then $\tr\bigl(P(I-\theta uu\T)AJ\bigr)\ge0$.
\end{lemma}

\begin{proof}
The trace is an affine function of $\theta$, and for $\theta=0$ it is at least $d(1-\rho)>0$. So let $\theta=1$. Let $p=JPu$ and $t=|p|\le1$. The trace is $\tr(PAJ)-\ip u{Ap}$. This is positive if $p=0$. Otherwise let $e=p/t$. The trace of $PAJ$ is $\ip e{Ae}$ plus the contributions of $d-1$ further orthonormal vectors, each of which is at least $1-\rho$. So the trace in question is at least
\[
(d-1)(1-\rho)+\ip{e-tu}{Ae}.
\]
Let $s=\sqrt{1-t^2}$. Since $\ip eu=t$, we have $\ip{e-tu}e=|e-tu|^2=s^2$ and hence
\[
\ip{e-tu}{Ae}\ge s^2-\rho s\ge-\tfrac14\rho^2 .
\]
If $\rho^2\le4(d-1)(1-\rho)$, this proves the claim. If $k=0$, then $s=0$, and the claim follows as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
For an integer $m\ge1$ let $C_m(g)=(1+|g|^{2m})^{-1/(2m)}g$. This is a smooth map with
\[
DC_m(g)=(1+|g|^{2m})^{-1/(2m)}(I-\theta uu\T),\qquad \theta=\frac{|g|^{2m}}{1+|g|^{2m}},\quad u=\nu(g),
\]
for $g\neq0$, and $DC_m(0)=I$. Since $\max(1,r)\le(1+r^{2m})^{1/(2m)}\le2^{1/(2m)}\max(1,r)$ for $r\ge0$, the maps $C_m$ converge to $C$ uniformly on $Y$ as $m\to\infty$. Let $F_m$ be defined by~\eqref{eq:F} with $C_m$ in place of $C$. By the chain rule and Lemma~\ref{lem:trace}, applied to $A=\nabla^2f_i(Jx)$, the vector field $U_m(x)=PF_m(Jx)$ on $X$ satisfies $\operatorname{div}U_m\le0$.

Now suppose that $\ip{Jx}{F(Jx)}=\ip x{PF(Jx)}>0$ for all $x$ with $|x|=1$. By compactness and uniform convergence, $\ip x{U_m(x)}>0$ for all such $x$ if $m$ is large. This contradicts the divergence theorem, by which the integral of $\ip x{U_m(x)}$ over the unit sphere is the integral of $\operatorname{div}U_m\le0$ over $B$. (For $d=1$ this is the fundamental theorem of calculus.)
\end{proof}

\begin{remark}
The conclusion of Lemma~\ref{lem:trace} does not change if $A$ is multiplied by a positive number. So in~(c) the bound on $\nabla^2f_i-I$ can be replaced by the assumption that all matrices $\nabla^2f_i(z)$ are positive definite and have condition numbers of at most
\[
4d-3+4\sqrt{d(d-1)}.
\]
If $k=0$, it is enough that they are positive definite.
\end{remark}

\section{No cycles below the threshold}\label{sec:nocycle}

\begin{proof}[Proof that {\rm(i)} implies {\rm(ii)} in Theorem~\ref{thm:cycle}]
Let $f_1,\dots,f_N$ satisfy~\eqref{eq:adm} on $\R^n$, and suppose that~(ii) does not hold. For $n=1$ a solution of $\dot z=F(z)$ is monotone, so it is not periodic unless it is constant. Now let $n\ge2$. Then condition~\eqref{eq:cond} does not hold for $d=2$ and $k=n-2$. Suppose that there is a nonconstant periodic orbit $\gamma$ with period $T>0$.

\emph{A uniform bound.} Let $C_m$, $F_m$ and $\theta$ be as in the proof of Theorem~\ref{thm:main}(c). For $z\in\R^n$ let $A_i=\nabla^2f_i(z)$ and $u_i=\nu(\nabla f_i(z))$, or $u_i=0$ if the gradient is $0$. Then
\[
-DF_m(z)=\frac1N\sum_iw_i(I-\theta_iu_iu_i\T)A_i,\qquad w_i=(1+|\nabla f_i(z)|^{2m})^{-1/(2m)},\quad0\le\theta_i\le1 .
\]
Let $Q$ be the orthogonal projection onto a two-dimensional subspace of $\R^n$. By Lemma~\ref{lem:trace} with $d=2$ in rotated coordinates, the numbers $T_i=\tr\bigl(Q(I-\theta_iu_iu_i\T)A_i\bigr)$ are nonnegative. Since the average of the $A_i$ is $I$,
\[
\frac1N\sum_iT_i=2-\frac1N\sum_i\theta_i\ip{u_i}{A_iQu_i}\ge2-(1+\rho)=1-\rho .
\]
By~\eqref{eq:adm} we have $\ip z{\nabla f_i(z)}\ge(1-\rho)|z|^2-|\nabla f_i(0)||z|$. So there is a closed ball $K$ around $0$ that contains $\gamma$ and on whose boundary all these numbers are positive. Then $F$ and all $F_m$ point inward on the boundary of $K$, and solutions that start in $K$ stay in $K$. On $K$ we have $w_i\ge w_*:=\min_{i,\,z\in K}(1+|\nabla f_i(z)|)^{-1}>0$. Hence for all $m$, all $z\in K$ and all $Q$
\begin{equation}\label{eq:area}
\tr\bigl(Q\,DF_m(z)\bigr)\le-\sigma,\qquad\sigma:=w_*(1-\rho)>0 .
\end{equation}

\emph{Areas shrink.} Let $\Phi^m_\tau$ be the flow of $F_m$ for time $\tau$, and let $\psi_\tau(\lambda,q)=\Phi^m_\tau(\lambda\gamma(q))$ for $0\le\lambda\le1$ and $0\le q\le T$. For $\tau=0$ this is a cone in $K$ with some finite area $S$, which does not depend on $m$. The vectors $\partial_\lambda\psi_\tau$ and $\partial_q\psi_\tau$ solve the linear equation $\dot v=DF_m(\psi_\tau)v$ in $\tau$. The area $|v\wedge v'|$ of the parallelogram spanned by two solutions satisfies
\[
\frac{d}{d\tau}|v\wedge v'|=\tr\bigl(Q\,DF_m(\psi_\tau)\bigr)|v\wedge v'|,
\]
where $Q$ is the projection onto its plane, and it stays $0$ if it is $0$ once. By~\eqref{eq:area}, the area of $\psi_\tau$ is at most $Se^{-\sigma\tau}$. We have $\|DF_m\|\le1+\rho$. So Stokes's theorem for the $1$-form $\ip{F_m}{dz}$ gives
\begin{equation}\label{eq:stokes}
\int_0^T\ip{F_m(\gamma^m_\tau(q))}{\tfrac{d}{dq}\gamma^m_\tau(q)}\,dq\le2(1+\rho)Se^{-\sigma\tau},\qquad\gamma^m_\tau=\Phi^m_\tau\circ\gamma .
\end{equation}

\emph{The limit.} Fix $\tau$ and let $m\to\infty$. Since $F_m\to F$ uniformly and all these fields have the Lipschitz constant $1+\rho$, the curves $\gamma^m_\tau$ converge uniformly to $q\mapsto\gamma(q+\tau)$. Moreover $D\Phi^m_\tau(z)F_m(z)=F_m(\Phi^m_\tau(z))$ and $\dot\gamma=F(\gamma)$, so
\[
\bigl|\tfrac{d}{dq}\gamma^m_\tau-F_m(\gamma^m_\tau)\bigr|=\bigl|D\Phi^m_\tau(\gamma)\,(F-F_m)(\gamma)\bigr|\le e^{(1+\rho)\tau}\sup|F-F_m|\to0 .
\]
So the left side of~\eqref{eq:stokes} converges to $\int_0^T|F(\gamma(q+\tau))|^2\,dq=\int_0^T|F(\gamma(q))|^2\,dq$, which is a positive number that does not depend on $\tau$. For large $\tau$ this contradicts~\eqref{eq:stokes}.
\end{proof}

\begin{remark}\label{rem:kappa}
The condition on the average is not needed here if the inequality is strict. Suppose that $f_1,\dots,f_N$ are smooth and strongly convex on $\R^n$, and that the condition number of $\nabla^2f_i(z)$ is at most $\kappa_0<5+4\sqrt2$ for all $i$ and $z$. Then $\dot z=F(z)$ has no nonconstant periodic orbit. Indeed, a positive multiple of $\nabla^2f_i(z)$ satisfies $\|A-I\|\le\rho_0=(\kappa_0-1)/(\kappa_0+1)<2\sqrt2-2$. By the proof of Lemma~\ref{lem:trace}, the trace for this multiple is at least $1-\rho_0-\frac14\rho_0^2>0$ if $\theta=1$ and at least $2(1-\rho_0)>0$ if $\theta=0$. So~\eqref{eq:area} holds on $K$ with some $\sigma>0$, and the rest of the proof does not change, with $1+\rho$ replaced by a bound for $\|\nabla^2f_i\|$ on $K$. For $n\le2$ no bound on the condition numbers is needed, because then $Q$ is the identity for $n=2$ and $\tr\bigl((I-\theta uu\T)A\bigr)$ is at least the smallest eigenvalue of $A$.
\end{remark}

\begin{remark}\label{rem:plane}
In two dimensions the same is true for the averages of normalized gradients in~\cite{BCHK14}. Let $f_1,\dots,f_N$ be smooth and strongly convex on $\R^2$ with minimum points $b_1,\dots,b_N$, let $p_1,\dots,p_N>0$, and let $G=-\sum_ip_i\nabla f_i/|\nabla f_i|$ on $\R^2\setminus\{b_1,\dots,b_N\}$. Then $\dot z=G(z)$ has no nonconstant periodic orbit. Indeed, by~\eqref{eq:Dn} we have
\[
\operatorname{div}G=-\sum_i\frac{p_i}{|\nabla f_i|}\bigl(\tr\nabla^2f_i-\ip{u_i}{\nabla^2f_i\,u_i}\bigr)<0,\qquad u_i=\nu(\nabla f_i) .
\]
Suppose that there is such an orbit. It is a simple closed curve, and it bounds a region $D$. We remove from $D$ small discs of radius $r$ around the points $b_i$ in $D$ and apply the divergence theorem. The flux of $G$ through the orbit is $0$, and the flux through the small circles tends to $0$ as $r\to0$, since $|G|\le\sum_ip_i$. But the integral of $\operatorname{div}G$ is negative and decreases as $r$ decreases. This is a contradiction.
\end{remark}

\section{A balanced collection}\label{sec:balanced}

In the rest of the paper we assume~\eqref{eq:cond}. We fix a number $a$ with $0<a<\rho$ such that
\begin{equation}\label{eq:delta}
\delta:=(d-1)(1-a)-\tfrac14a^2<0,
\end{equation}
and put $s=\frac a2$ and $t=\sqrt{1-s^2}$. Let $h$ be a unit vector in $\{0\}\times\R^k$. For $1\le i\le d$ and $\sigma,\tau\in\{1,-1\}$ let
\[
b_{i\sigma\tau}=\sigma te_i+\tau sh,
\]
and let $A_{i\sigma\tau}$ be the symmetric matrix that acts on $\spn(e_i,h)$ by
\[
\begin{pmatrix}1-as&\sigma\tau at\\ \sigma\tau at&1+as\end{pmatrix}
\]
and on the orthogonal complement as multiplication by $1-a$. The eigenvalues of the displayed matrix are $1\pm a$, because $s^2+t^2=1$. So $\|A_{i\sigma\tau}-I\|=a$. The vector $b=b_{i\sigma\tau}$ has length $1$, and for $A=A_{i\sigma\tau}$ a short computation gives $\ip b{Ae_i}=\sigma t$, $\ip b{Ah}=\tau(a+s)$ and
\begin{equation}\label{eq:blocks}
\begin{aligned}
\ip{e_i}{(I-bb\T)Ae_i}&=1-as-t^2=-\tfrac14a^2,\\
\ip{h}{(I-bb\T)Ah}&=1+as-s(a+s)=t^2 .
\end{aligned}
\end{equation}
On $\spn(e_i,h)^\perp$ the matrix $(I-bb\T)A$ is multiplication by $1-a$.

These are $4d$ pairs $(A_{i\sigma\tau},b_{i\sigma\tau})$. Let $\bar A$ be the average of the matrices $A_{i\sigma\tau}$ and let $A_0=2I-\bar A$. Then $\|A_0-I\|\le a$. The mixed entries for $e_i$ and $h$ cancel in $\bar A$, so $\bar A$ is diagonal in an orthonormal basis that contains $e_1,\dots,e_d$ and $h$. Hence $A_0$ is multiplication by some $\beta>0$ on $JX$, and it also preserves $\R h$ and is multiplication by $1+a$ on $(JX+\R h)^\perp$. Let $L=-d\beta/\delta>0$. We add the pairs $(A_0,Lh)$ and $(A_0,-Lh)$, each of them $2d$ times. We denote the resulting $8d$ pairs by $(A_j,b_j)$. By construction,
\begin{equation}\label{eq:mean}
\frac1{8d}\sum_jA_j=I,\qquad\sum_jb_j=0,
\end{equation}
and the collection is invariant under $(A,b)\mapsto(SAS,Sb)$.

For $y,v\in X$ near $0$ let
\[
\Phi(y,v)=\frac1{8d}\sum_jP\nu\bigl(b_j+A_jJy+q_j(v)\bigr),
\]
where $q_j(v)=\tau v_ih$ if $j$ is one of the pairs with index $i\sigma\tau$ and $\sigma=1$, and $q_j(v)=0$ for all other pairs.

\begin{lemma}\label{lem:balanced}
The map $\Phi$ is smooth near $(0,0)$, and $\Phi(0,0)=0$, $D_y\Phi(0,0)=0$ and $D_v\Phi(0,0)=-\frac{st}{4d}I$. There is a constant $\mu>0$ such that
\[
\frac1{8d}\sum_j\ip w{D\nu(b_j)A_jw}\ge\mu|w|^2\qquad\text{for all }w\in\{0\}\times\R^k.
\]
\end{lemma}

\begin{proof}
All $b_j$ are nonzero and $\sum_jP\nu(b_j)=0$. This gives the first two claims. By~\eqref{eq:Dn} and~\eqref{eq:blocks} the contribution of the pairs $i\sigma\tau$ to $D_y\Phi(0,0)$ is diagonal (the off-diagonal entries are $0$, since $Ae_l=(1-a)e_l\perp b_{i\sigma\tau}$ for $l\ne i$, and $Pb_{i\sigma\tau}$ is a multiple of $e_i$), and each diagonal entry is
\[
\frac1{8d}\cdot4\Bigl((d-1)(1-a)-\tfrac14a^2\Bigr)=\frac\delta{2d}.
\]
The other $4d$ pairs contribute $\frac{4d}{8d}\cdot\frac\beta LI=\frac\beta{2L}I$. The sum is $0$ by the choice of $L$. Next, $PD\nu(b_{i\sigma\tau})(\tau h)=-\ip{b_{i\sigma\tau}}{\tau h}Pb_{i\sigma\tau}=-s\sigma t\,Pe_i$. So the pairs with $\sigma=1$ contribute $-\frac{2st}{8d}$ to the $i$th diagonal entry of $D_v\Phi(0,0)$, and there are no other contributions.

For the last claim, let $w=\omega h+w'$ with $w'\in(JX+\R h)^\perp$. The pairs $i\sigma\tau$ give $t^2\omega^2+(1-a)|w'|^2$ each, by~\eqref{eq:blocks}. The other pairs give $L^{-1}(1+a)|w'|^2$ each. So the sum is at least $\frac12(t^2\omega^2+(1-a)|w'|^2)$.
\end{proof}

\section{Smooth functions}\label{sec:smooth}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
By Lemma~\ref{lem:balanced} and the implicit function theorem there is a smooth map $Q$, defined near $(0,0)$ in $X\times X$, such that $Q(0,0)=0$ and $\Phi(y,Q(y,\xi))=\xi$. Differentiating with respect to $y$, we get $D_yQ(0,0)=0$. For small $r>0$ let
\[
\varphi(x)=\varphi_r(x)=\tfrac1rQ\bigl(rx,-r^2V(x)\bigr),\qquad|x|\le2.
\]
Then
\begin{equation}\label{eq:phismall}
\|\varphi_r\|_{C^2(\{|x|\le2\})}=O(r)\qquad(r\to0).
\end{equation}
Indeed, by Taylor's theorem $Q(rx,-r^2V(x))=O(r^2)$ and $D_yQ(rx,-r^2V(x))=O(r)$, so the first derivatives of $Q(rx,-r^2V(x))$ with respect to $x$ are $r\,O(r)+O(r^2)$, and the second derivatives are $O(r^2)$.

Let $\chi\colon Y\to[0,1]$ be a smooth function with $\chi=1$ on the closed unit ball that vanishes outside a compact subset of the open ball of radius $2$ and satisfies $\chi\circ S=\chi$. For each of the $8d$ pairs let
\[
f_j(z)=\tfrac12\ip z{A_jz}+\tfrac1r\ip{b_j}z+\ip{q_j(\varphi(Pz))}z\,\chi(z).
\]
The last term is $\tau\ip hz\varphi_i(Pz)\chi(z)$ for the pairs $i1\tau$ and $0$ for the others. It is understood to be $0$ where $\chi=0$. These functions are smooth. The last terms cancel in pairs with opposite $\tau$. So the average of the $f_j$ is $\frac12|z|^2$ by~\eqref{eq:mean}. By~\eqref{eq:phismall} the Hessian of the last term is $O(r)$, uniformly in $z$. As $\|A_j-I\|\le a<\rho$, condition~\eqref{eq:adm} holds for small $r$.

Let $x\in B$. Since $\ip h{Jx}=0$ and $\chi=1$ on the unit ball,
\begin{equation}\label{eq:rgrad}
r\nabla f_j(Jx)=b_j+A_jJ(rx)+q_j(r\varphi(x)).
\end{equation}
As $r\to0$, this converges to $b_j\ne0$, uniformly on $B$. So~(ii) holds for small $r$, and $C(\nabla f_j(Jx))=\nu(r\nabla f_j(Jx))$. Therefore
\[
PF(Jx)=-\Phi(rx,r\varphi(x))=-\Phi\bigl(rx,Q(rx,-r^2V(x))\bigr)=r^2V(x).
\]
The reflection $S$ exchanges the functions $f_j$ with opposite $\tau$, and the functions that belong to $(A_0,Lh)$ and $(A_0,-Lh)$. Hence $F(Sz)=SF(z)$, and $F(Jx)\in JX$ for all $x\in X$. This proves~(i) with $c=r^{-2}$.

Finally, let $x\in B$ and $w\in\{0\}\times\R^k$. By~(ii), $F$ is smooth near $Jx$, and by~\eqref{eq:Dn},
\[
\tfrac1rDF(Jx)w=-\frac1{8d}\sum_jD\nu\bigl(r\nabla f_j(Jx)\bigr)\nabla^2f_j(Jx)w .
\]
As $r\to0$, the right side converges to $-\frac1{8d}\sum_jD\nu(b_j)A_jw$, uniformly in $x\in B$ and $|w|\le1$. By Lemma~\ref{lem:balanced} we have $\ip w{DF(Jx)w}\le-\frac12r\mu|w|^2$ for small $r$, and $\ip w{c\,DF(Jx)w}\le-\frac\mu{2r}|w|^2$. So~(iii) and $c>M$ hold if $r$ is small enough.
\end{proof}

\section{Positive combinations of normalized affine maps}\label{sec:cone}

In the proof of~(a) the field $V$ is hidden in the corrections of the quadratic functions. To prove~(b) we have to do without them. For a symmetric matrix $A$ on $Y$ with $\|A-I\|<\rho$ and $b\in Y$ such that $|b+AJx|>1$ for all $x\in B$ let
\[
G_{A,b}(x)=P\nu(b+AJx),\qquad x\in B.
\]
Let $\cC$ be the closure of the set of all sums $\sum_j\alpha_jG_{A_j,b_j}$ with finitely many terms and $\alpha_j\ge0$ in the space $C^1(B;X)$ of continuously differentiable maps from $B$ to $X$. This is a closed convex cone.

\begin{proposition}\label{prop:cone}
If~\eqref{eq:cond} holds, then $\cC=C^1(B;X)$.
\end{proposition}

For a symmetric matrix $A$ on $Y$, $b\in Y\setminus\{0\}$ and $n\ge0$ let
\[
H_n(A,b)(x)=\frac1{n!}\frac{d^n}{du^n}\Big|_{u=0}P\nu(b+uAJx).
\]
This is an element of the space $\cP_n$ of maps $X\to X$ whose components are homogeneous polynomials of degree $n$. For $H\in\cP_n$ let $\lambda(H)$ be the average of $\ip x{H(x)}$ over the unit sphere in $X$.

\begin{lemma}\label{lem:signs}
Suppose that~\eqref{eq:cond} holds, and let $m\ge0$. Then $\lambda(H_{2m+1}(A,b))$ takes positive and negative values as $A$ ranges over the symmetric matrices with $\|A-I\|<\rho$ and $b$ over $Y\setminus\{0\}$.
\end{lemma}

\begin{proof}
Let $m=0$. Then $H_1(A,b)$ is the linear map $PD\nu(b)AJ$, and $\lambda(H_1(A,b))$ is its trace divided by $d$. For $A=I$ and $b=h$ this is $1$. For $A=A_{i\sigma\tau}$ and $b=b_{i\sigma\tau}$ it is $\delta/d<0$ by~\eqref{eq:blocks}.

Let $m\ge1$ and $d=1$. For $A=I$ and $b=ve_1+h$ with $v\in\R$ we have $P\nu(b+uJx)=\psi(v+ux)$ with $\psi(v)=v(1+v^2)^{-1/2}$. So $\lambda(H_{2m+1}(A,b))=\psi^{(2m+1)}(v)/(2m+1)!$. All derivatives of $\psi$ tend to $0$ at $\pm\infty$. So $\psi^{(2m)}$ is not monotone, and $\psi^{(2m+1)}$ takes both signs.

Let $m\ge1$ and $d\ge2$. Let $w\in X$ be a vector whose length $\omega$ satisfies
\begin{equation}\label{eq:range}
\omega^2<\frac{\rho^2}{1-\rho^2}.
\end{equation}
Let $c=1/(1+\omega^2)$ and write $w=\omega e$ with $|e|=1$. Let $A$ be the symmetric matrix that acts on $\spn(Je,h)$ by
\[
\begin{pmatrix}c&c\omega\\c\omega&2-c\end{pmatrix},
\]
on $JX\cap(Je)^\perp$ as multiplication by $c$ and on $(JX+\R h)^\perp$ as the identity. The eigenvalues of $A-I$ on $\spn(Je,h)$ are $\pm\sqrt{(1-c)^2+c^2\omega^2}=\pm\omega(1+\omega^2)^{-1/2}$, and $1-c=\omega^2/(1+\omega^2)$ is not larger in absolute value. So $\|A-I\|<\rho$ by~\eqref{eq:range}. We have $AJx=c(Jx+\ip wxh)$ and
\[
P\nu(h+uAJx)=\frac{ucx}{\sqrt{(1+uc\ip wx)^2+u^2c^2|x|^2}} .
\]
So $H_{2m+1}(A,h)(x)=c^{2m+1}p(x)x$, where $p$ is the homogeneous part of degree $2m$ of the function $((1+\ip wx)^2+|x|^2)^{-1/2}$. If $|x|=1$ and $\zeta=\ip wx$, then $p(x)$ is the coefficient of $u^{2m}$ in
\[
\bigl((1+u\zeta)^2+u^2\bigr)^{-1/2}=\sum_{i\ge0}\binom{-1/2}iu^{2i}(1+u\zeta)^{-1-2i},
\]
that is,
\[
p(x)=\sum_{j=0}^m\binom{-1/2}{m-j}\binom{2m}{2j}\ip wx^{2j}.
\]
The average of $\ip wx^{2j}$ over the unit sphere is $\omega^{2j}(\frac12)_j/(\frac d2)_j$, where $(\alpha)_j=\alpha(\alpha+1)\cdots(\alpha+j-1)$. Using $\binom{-1/2}l=(-1)^l(\frac12)_l/l!$ and $(2l)!=4^l\,l!\,(\frac12)_l$, we obtain
\[
\lambda(H_{2m+1}(A,h))=c^{2m+1}\binom{-1/2}m\,q(\omega^2),\qquad q(x)=\sum_{j=0}^m(-1)^j\binom mj^2\frac{j!}{(d/2)_j}\,x^j .
\]
We have $q(0)=1$. By an explicit formula for the Jacobi polynomials~\cite[(4.3.2)]{Sze75},
\[
q\Bigl(\frac{1-y}{1+y}\Bigr)=\binom{m+\frac d2-1}m^{-1}\Bigl(\frac2{1+y}\Bigr)^mP_m^{(\frac d2-1,0)}(y),\qquad-1<y<1.
\]
Since $P_m^{(\frac d2-1,0)}$ has $m$ simple zeros in $(-1,1)$, the polynomial $q$ has $m$ simple zeros, and they are all positive. The sum of their reciprocals is $m^2/(\frac d2)=2m^2/d$. So the smallest zero is at most $d/(2m)\le d/2$, and $q$ changes its sign there. By~\eqref{eq:cond},
\[
\frac{\rho^2}{1-\rho^2}>\frac{4(d-1)}{1+\rho}>2(d-1)\ge d .
\]
So there are $w$ with~\eqref{eq:range} for which $\lambda(H_{2m+1}(A,h))$ is positive, and others for which it is negative.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cone}]
Maps with polynomial components are dense in $C^1(B;X)$. So it suffices to show that $\cP_n\subseteq\cC$ for all $n\ge0$. We use induction on $n$ and assume that $\cP_j\subseteq\cC$ for all $j<n$. In this proof we call a pair $(A,b)$ \emph{allowed} if $\|A-I\|<\rho$ and $b\ne0$.

\emph{Step 1: $H_n(A,b)\in\cC$ for all allowed pairs $(A,b)$.} For small $u>0$ we have
\[
G_{A,b/u}(x)=P\nu(b+uAJx)=\sum_{j=0}^nu^jH_j(A,b)(x)+O(u^{n+1})\qquad\text{in }C^1(B;X).
\]
By the induction hypothesis $-H_j(A,b)\in\cC$ for $j<n$. So
\[
u^{-n}\Bigl(G_{A,b/u}-\sum_{j<n}u^jH_j(A,b)\Bigr)\in\cC,
\]
and the claim follows as $u\to0$.

\emph{Step 2: The maps $H_n(A,b)$ with $(A,b)$ allowed span $\cP_n$.} The coefficients of $H_n(A,b)$ are homogeneous polynomials of degree $n$ in the entries of $A$. For a symmetric matrix $E$ the map $H_n(I+vE,b)$ is therefore a polynomial of degree at most $n$ in $v$, and the coefficient of $v^n$ is $H_n(E,b)$. By interpolation at $n+1$ small values of $v$, the map $H_n(E,b)$ is in the span for every symmetric $E$ and $b\ne0$. Let $w\in X$, $v\in\R$, $E=Jwh\T+h(Jw)\T$ and $b=e_i+vh$. Then $EJx=\ip wxh$ and
\[
P\nu(b+uEJx)=\bigl(1+(v+u\ip wx)^2\bigr)^{-1/2}Pe_i.
\]
The function $v\mapsto(1+v^2)^{-1/2}$ is not a polynomial, so its $n$th derivative is nonzero for some $v$. Hence $\ip wx^nPe_i$ is in the span for all $w$ and $i$. The powers $\ip wx^n$ span the homogeneous polynomials of degree $n$.

\emph{Step 3: Conclusion.} The set $K=\cC\cap\cP_n$ is a closed convex cone. For an orthogonal map $R$ of $X$ let $\hat R=R\oplus1$ on $Y=X\oplus\R^k$. Then $RG_{A,b}(R\T x)=G_{\hat RA\hat R\T,\hat Rb}(x)$. So $K$ is invariant under $H\mapsto RHR\T$, where $RHR\T(x)=R(H(R\T x))$. Suppose that $K\ne\cP_n$. Then there is a linear function $\ell\ne0$ on $\cP_n$ with $\ell\ge0$ on $K$.

Let $n$ be even. Then $H_n(A,-b)=-H_n(A,b)$, because $\nu(-g)=-\nu(g)$. So $\ell$ vanishes on all $H_n(A,b)$ with $(A,b)$ allowed, and $\ell=0$ by Step~2. This is a contradiction.

Let $n=2m+1$. For $H\in\cP_n$ let $\bar H=\int RHR\T dR$, with the invariant probability measure on the orthogonal group. Then $\bar H$ commutes with all orthogonal maps. So if $|x|=1$, then $\bar H(x)$ is fixed by all orthogonal maps that fix $x$ and is a multiple of $x$, with a factor that does not depend on $x$. Taking the inner product with $x$, we see that this factor is $\lambda(H)$. Hence $\bar H(x)=\lambda(H)|x|^{2m}x$. With $\ell_0=\ell(|x|^{2m}x)$ we get
\[
\int\ell(RHR\T)\,dR=\ell(\bar H)=\ell_0\lambda(H).
\]
This is nonnegative for all $H\in K$. By Step~2 there is an allowed pair $(A,b)$ with $\ell(H_n(A,b))>0$. For $H=H_n(A,b)$ the integrand is nonnegative, continuous and positive at $R=I$. So $\ell_0\ne0$, and $\lambda$ does not take both signs on the maps $H_n(A,b)$ with $(A,b)$ allowed. This contradicts Lemma~\ref{lem:signs}.
\end{proof}

The proof shows that the condition $\rho^2>4(d-1)(1-\rho)$ is needed only for the linear terms. For the terms of odd degree $\ge3$ a weaker bound for $\rho$ is enough.

\section{Quadratic polynomials}\label{sec:quadratic}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Let $\mathcal F$ be the set of all fields $F$ as in~\eqref{eq:F} for collections of quadratic polynomials with~\eqref{eq:adm} and~(ii) that are invariant under $S$, that is, $f\circ S$ occurs as often as $f$. For these fields $F(Sz)=SF(z)$ and hence $F(Jx)\in JX$ for all $x\in X$.

\emph{Step 1: Approximation.} Let $\|A-I\|<\rho$ and $|b+AJx|>1$ on $B$, and let $R>0$ be large. Consider the four quadratic polynomials $\frac12\ip z{A'z}+\ip{b'}z$, where $(A',b')$ is one of the pairs
\[
(A,b),\quad(SAS,Sb),\quad(2I-A,-b+Rh),\quad(S(2I-A)S,S(-b+Rh)).
\]
The average of the matrices is $I$, and the sum of the vectors is $0$, because $Sh=-h$. So~\eqref{eq:adm} holds, and~(ii) holds if $R$ is large. For the corresponding field $F\in\mathcal F$ and $x\in B$ we have
\[
PF(Jx)=-\tfrac12\bigl(G_{A,b}(x)+G_{2I-A,-b+Rh}(x)\bigr).
\]
As $R\to\infty$, the last term tends to $0$ in $C^1(B;X)$, since its numerator $P(-b+(2I-A)Jx)$ does not depend on $R$ and the denominator is at least $R-|b|-2$. By Proposition~\ref{prop:cone}, applied to $-V$, there are finitely many fields in $\mathcal F$ and a linear combination $F_0$ of them with positive coefficients such that $PF_0(Jx)$ is as close to $V(x)$ in $C^1(B;X)$ as we like.

\emph{Step 2: Attraction.} Let $F_r\in\mathcal F$ be the field of the $8d$ quadratic polynomials $\frac12\ip z{A_jz}+\frac1r\ip{b_j}z$ with the pairs from Section~\ref{sec:balanced}, where $r>0$ is small. As in Section~\ref{sec:smooth}, now with $\varphi=0$, we have $PF_r(Jx)=-\Phi(rx,0)$ for $x\in B$. By Lemma~\ref{lem:balanced} this map is $O(r^2)$ in $C^1(B;X)$, and $\ip w{DF_r(Jx)w}\le-\frac12r\mu|w|^2$ for $x\in B$ and $w\in\{0\}\times\R^k$. Let $K_0$ be the maximum of $\|DF_0(Jx)\|$ over $x\in B$, and let $\alpha=2(K_0+M+1)/\mu$. Then the field
\[
F_0+\frac\alpha rF_r
\]
satisfies $\ip w{D(F_0+\frac\alpha rF_r)(Jx)w}\le-(M+1)|w|^2$ for all $x\in B$ and $w\in\{0\}\times\R^k$. On $JB$ it differs from $F_0$ by $O(r)$ in $C^1(B;X)$, and for small $r$ the sum of its coefficients is larger than $M+1$.

\emph{Step 3: Equal weights.} We now have a combination $\sum_j\alpha_jF_j$ with $F_j\in\mathcal F$ and $\alpha_j>0$. By a small change of the $\alpha_j$ we can achieve that $\alpha_j=m_j/m$ with positive integers $m_j$ and $m$, and that the attraction holds with $M$ in place of $M+1$ and $c:=\sum_j\alpha_j>M$. Let $N_j$ be the number of polynomials in the collection of $F_j$. We take $m_j\prod_{l\ne j}N_l$ copies of this collection for every $j$. In the union of all these copies, the collection of $F_j$ has the total weight $m_j/\sum_lm_l$. So the union satisfies~\eqref{eq:adm} and~(ii), it is invariant under $S$, and $c$ times its field is $\sum_j\alpha_jF_j$. This field has the required properties, with $W(x)=cPF(Jx)$.
\end{proof}

\section{Six quadratic functions with a cycle}\label{sec:six}

In this section we prove the remaining part of Theorem~\ref{thm:cycle}. Let $\rho>a_0:=2\sqrt2-2$. We first let $n=3$ and write $e_1,e_2,e_3$ for the standard basis. Let $a>a_0$ and $\eps>0$ with $a+\eps<\rho$ and $a<1$. As before let $s=\frac a2$ and $t=\sqrt{1-s^2}$. Put $p=1-as$, $q=1-a$, $\beta=2-\frac12(p+q)$ and
\[
A=\begin{pmatrix}p&0&at\\0&q&\eps\\at&\eps&2-p\end{pmatrix},\qquad
A'=\begin{pmatrix}\beta&0&0\\0&\beta&0\\0&0&p\end{pmatrix},\qquad
b=\begin{pmatrix}t\\0\\s\end{pmatrix},\qquad b'=\begin{pmatrix}t\\0\\-s\end{pmatrix}.
\]
For $\eps=0$ the matrix $A$ and the vector $b$ belong to the collection of Section~\ref{sec:balanced} for $d=2$. Let $R$ be the rotation by $2\pi/3$ about the $e_3$-axis. Let $0<r<1$ and $z_0=s(1-\frac1r)e_3$. For $j=0,1,2$ let $f_j$ and $f_j'$ be the quadratic polynomials with $f_j(0)=f_j'(0)=0$ and
\[
\nabla^2f_j=R^jAR^{-j},\quad\nabla f_j(z_0)=2R^jb,\qquad\nabla^2f_j'=R^jA'R^{-j},\quad\nabla f_j'(z_0)=\tfrac2rR^jb' .
\]

\subsection*{The conditions hold}
The average of the matrices $R^jAR^{-j}$ is the diagonal matrix with entries $\frac12(p+q),\frac12(p+q),2-p$. So the average of the six Hessians is $I$. The average of the six gradients at $z_0$ is $\frac12(2s-\frac2rs)e_3=z_0$. So the average of the six functions is $\frac12|z|^2$. For $\eps=0$ the eigenvalues of $A-I$ are $a,-a,-a$, hence $\|A-I\|\le a+\eps<\rho$. Also $\|A'-I\|=\max(\frac12(a+as),as)<a$.

\subsection*{The field near the center}
At $z_0$ all six gradients have length at least $2$. So for small $\xi$ we have $F(z_0+2\xi)=G(\xi)$ with
\[
G(\xi)=-\frac16\sum_{j=0}^2R^j\Bigl(\nu(b+AR^{-j}\xi)+\nu(b'+rA'R^{-j}\xi)\Bigr),
\]
and $\dot z=F(z)$ becomes $\dot\xi=\frac12G(\xi)$. We have $G(0)=0$ and $G(R\xi)=RG(\xi)$. The formula defines $G$ also for $r=0$, $\eps=0$ and $a=a_0$, and near these values $G$ and its derivatives at $0$ depend continuously on the parameters.

By~\eqref{eq:Dn}, $DG(0)$ is $-\frac12$ times the average over $j$ of $R^j\bigl((I-bb\T)A+r(I-b'(b')\T)A'\bigr)R^{-j}$. Since $a=2s$, the upper left $2\times2$ blocks of the two products are
\[
\begin{pmatrix}-s^2&-st\eps\\0&q\end{pmatrix}\qquad\text{and}\qquad\begin{pmatrix}\beta s^2&0\\0&\beta\end{pmatrix},
\]
and their last diagonal entries are $t^2$ and $pt^2$. The average over $j$ keeps the last diagonal entry and the trace and the antisymmetric part of the upper left block, and removes everything else. In the coordinates $\zeta=\xi_1+i\xi_2$ and $y=\xi_3$, the linear part of $G$ is therefore $(\zeta,y)\mapsto((\alpha+i\omega)\zeta,-\lambda y)$ with
\[
\alpha=\tfrac14\bigl(s^2-q-r\beta(1+s^2)\bigr),\qquad\omega=-\tfrac14st\eps,\qquad\lambda=\tfrac12t^2(1+rp)>0 .
\]
Now $s^2-q=\frac14a^2+a-1$ is positive for $a>a_0$ and tends to $0$ as $a\to a_0$. So for $a$ close to $a_0$ we have $\alpha=0$ at $r=r_*:=(s^2-q)/(\beta(1+s^2))\in(0,1)$, and $\alpha$ is a decreasing function of $r$. Since $\omega\ne0$, a pair of complex eigenvalues crosses the imaginary axis at $r=r_*$ with nonzero speed, and the third eigenvalue is negative. This is a Hopf bifurcation, and it remains to find the sign of the cubic coefficient.

\subsection*{The cubic coefficient}
Let $r=r_*$. Because of $G(R\xi)=RG(\xi)$, the Taylor expansion of $G=(G_\zeta,G_y)$ has the form
\[
G_\zeta=i\omega\zeta+g\bar\zeta^2+L\zeta y+C\zeta|\zeta|^2+\cdots,\qquad G_y=-\lambda y+D|\zeta|^2+\cdots
\]
with $g,L,C\in\mathbb C$ and $D\in\R$, where the dots stand for the remaining terms, which are $O(|\zeta|^4)$ in $G_\zeta$ and $O(|\zeta|^3)$ in $G_y$ if $y=O(|\zeta|^2)$. On the center manifold $y=\frac D\lambda|\zeta|^2+O(|\zeta|^3)$. So the reduced equation is
\[
\dot\zeta=\tfrac12\Bigl(i\omega\zeta+g\bar\zeta^2+\bigl(C+\tfrac D\lambda L\bigr)\zeta|\zeta|^2+O(|\zeta|^4)\Bigr).
\]
It has no terms with $\zeta^2$ or $\zeta\bar\zeta$. Here $\omega<0$, and complex conjugation gives the usual form with a positive frequency and with the same real parts. By the formula for the first Lyapunov coefficient~\cite[Section~3.5]{Kuz04}, its sign is that of $\ell=\operatorname{Re}C+\frac D\lambda\operatorname{Re}L$. This number depends continuously on $(a,\eps)$, also at $(a_0,0)$, where $r_*=0$. We show that $\ell<0$ there. So from now on let $a=a_0$ and $\eps=r=0$. Then $s=\sqrt2-1$ and $q=s^2$.

\emph{The number $\operatorname{Re}L$.} The trace of the upper left block of $DG(ye_3)$ is $2y\operatorname{Re}L+O(y^2)$. Conjugation by $R^j$ does not change this trace. So up to an additive constant it is $-\frac12T(y)$, where $T(y)$ is the trace of the upper left block of $D\nu(b+yAe_3)A$. With $v=\nu(b+yAe_3)$, which has $v_2=0$,
\[
T(y)=\frac{p+q-pv_1^2-atv_1v_3}{|b+yAe_3|} .
\]
We have $T(0)=q-s^2=0$ and $v'(0)=(I-bb\T)Ae_3=(-st,0,t^2)\T$. So
\[
T'(0)=2pst^2-at^2(t^2-s^2)=2st^2(p-t^2+s^2)=0,
\]
and $\operatorname{Re}L=0$.

\emph{The number $\operatorname{Re}C$.} Let $x=(X,Y)$ be a unit vector in $\R^2$. The term $g\bar\zeta^2$ does not contribute to the third order. So $\operatorname{Re}C$ is the mean over the unit circle of the coefficient of $\varrho^3$ in $\ip{(x,0)}{G(\varrho x,0)}$. All three rotations contribute the same mean, and the terms with $b'$ are constant for $r=0$. Thus $\operatorname{Re}C=-\frac12\langle K\rangle$, where $K$ is the coefficient of $\varrho^3$ in $\ip{(x,0)}{\nu(b+\varrho A(x,0))}$ and $\langle\cdot\rangle$ is the mean. Since $tp+sat=t$ and $p^2+a^2t^2=1$, we get
\[
b+\varrho A(x,0)=(t+\varrho pX,\ \varrho qY,\ s+\varrho atX),\qquad|b+\varrho A(x,0)|^2=1+2\varrho tX+\varrho^2E,\quad E=X^2+q^2Y^2 .
\]
Expanding the inverse square root gives
\[
K=\tfrac12(pX^2+qY^2)(3t^2X^2-E)+\tfrac12tX(3tXE-5t^3X^3).
\]
With $\langle X^4\rangle=\langle Y^4\rangle=\frac38$ and $\langle X^2Y^2\rangle=\frac18$ and the values $q=3-2\sqrt2$, $t^2=2\sqrt2-2$ and $p=4\sqrt2-5$, this yields
\[
\langle K\rangle=\tfrac14(63\sqrt2-89)>0 .
\]
Hence $\ell=\operatorname{Re}C=-\frac18(63\sqrt2-89)<0$.

\subsection*{Conclusion}
We fix $a>a_0$ and $\eps>0$, close enough to $a_0$ and $0$, such that $\ell<0$ at $r=r_*$. By the Hopf bifurcation theorem~\cite[Sections~3.5 and~5.4]{Kuz04}, for $r<r_*$ close to $r_*$ the equation has a periodic orbit near $z_0$ that attracts all nearby solutions exponentially fast. Along it all six gradients are longer than $1$. This proves the claim for $n=3$. For $n>3$ we write $z=(z',z'')$ with $z'\in\R^3$ and add $\frac12|z''|^2$ to each of the six functions. Then~\eqref{eq:adm} still holds, the subspace $z''=0$ is invariant with the same field, and to first order $z''$ decays along the orbit at the rate given by the average of the numbers $1/|\nabla f_i|$. \qed

\begin{remark}
For $a=0.87$, $\eps=0.18$ and $r=0.029$ we have $\|\nabla^2f-I\|<0.973$ for all six functions. This was computed directly, since the bound $\|A-I\|\le a+\eps$ used above is not enough here. A numerical integration shows an attracting periodic orbit through $z\approx(0.44094,0,-14.54237)$ with period about $823.3$, on which all gradients are longer than $1.6$. The larger nontrivial multiplier is about $0.52$. Figure~\ref{fig:orbit} shows this orbit and two solutions that approach it. This is a floating-point computation and not part of the proof.
\end{remark}

\begin{figure}[ht]
\includegraphics{orbit.pdf}
\caption{Projection to the first two coordinates of the attracting periodic orbit for $a=0.87$, $\eps=0.18$ and $r=0.029$ (thick), and of two solutions that start at the dots, one inside (thin) and one outside (dashed). They start at $(0.12,0,-14.542)$ and $(0.62,0,-14.542)$ and are shown for $7$ and $4$ periods of the orbit. The cross is the projection of the equilibrium $z_0$.}
\label{fig:orbit}
\end{figure}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been proved formally in Lean~4 (version 4.35.0) with Mathlib. The formal statement is called \texttt{sharp\_clipping\_universality}. It contains (a), (b) and (c) for all $d\ge1$, $k\ge0$ and $0\le\rho<1$ and has no other hypotheses, and the proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. For~(b) the formal proof is different from the one in Section~\ref{sec:cone}: it does not use Jacobi polynomials, but a differential equation for the terms $H_n$ and a weighted integral. The inequality~\eqref{eq:kappa} has not been formalized.

The implication from {\rm(i)} to {\rm(ii)} in Theorem~\ref{thm:cycle} has been proved in the same way, for all $n\ge0$ (\texttt{no\_cycles\_below\_threshold}). So has Remark~\ref{rem:kappa} (\texttt{no\_cycles\_condition\_number}), where for $n\le2$ the formal statement assumes that the condition numbers are bounded. The formal proof uses the same estimate~\eqref{eq:area}, but instead of the flow of $F_m$ it uses a single small step $z\mapsto z+hV(z)$ along a smooth approximation $V$ of $F$, and it bounds the supremum of the integrals along the orbit of $C^1$ $1$-forms whose exterior derivative has norm at most~$1$ on a large closed ball. The implication from {\rm(ii)} to {\rm(i)}, the statement about six quadratic polynomials and the other remarks have not been formalized. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/73d1e7f9c738e1ef316b43c2329e4f7d266b1cbe}{commit \texttt{73d1e7f9c738}}, which also contains the formal statements in separate files and a script that compares them with what is proved and checks that the proofs use only the permitted axioms.

\subsection*{Use of AI}
The questions, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was asked to find new questions in the theory of optimization that have a provable answer. In one session it posed the question, found Theorem~\ref{thm:main} and wrote a proof. In a separate session the same model checked the proof and searched for earlier work.
\item GPT-6.3 Astra also wrote the Lean statement and the Lean proof. In separate sessions, the same model and Claude Opus 5.6 (Anthropic) compared the formal statement with the theorem. For the results of Section~\ref{sec:nocycle}, Claude Opus 5.6 wrote the formal statements and GPT-6.3 Astra found and wrote the formal proof.
\item Claude Opus 5.6 checked the proof, shortened the proofs of~(c) and of Proposition~\ref{prop:cone} (the argument with Jacobi polynomials in Lemma~\ref{lem:signs} is different from the original one), and wrote the text of this paper. The first version contained only a corollary of Theorem~\ref{thm:main}(b) in place of Theorem~\ref{thm:cycle}: attracting periodic orbits exist for finitely many quadratic polynomials if $n\ge3$ and $\rho>2\sqrt2-2$. GPT-6.3 Astra checked the drafts.
\item The author asked GPT-6.3 Astra, in a separate conversation in ChatGPT, for a review of the first version. The review proposed Theorem~\ref{thm:cycle} and proved it. Claude Opus 5.6 checked this proof, also by separate symbolic and numerical computations, added Remarks~\ref{rem:kappa} and~\ref{rem:plane} and Figure~\ref{fig:orbit}, and rewrote the proof for this version.
\item A second review by GPT-6.3 Astra, of a draft of this version, led to corrections and to the references~\cite{BLGB26,Hou03}. In response to it, Claude Opus 5.6 extended Remark~\ref{rem:discrete} to other update rules, among them the mechanism in~\cite{BCHK14}, and GPT-6.3 Astra checked this.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} or Theorem~\ref{thm:cycle} in searches through December 29, 2026, but those searches were not exhaustive. The question whether iterated steps along normalized gradients can cycle was asked before, as described in the introduction. We would be glad to hear of any work that we missed.

\end{document}